\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=27mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,61,82}
\definecolor{link}{RGB}{0,99,103}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,pdfauthor={Jian-Tong Hou}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\Nat}{\operatorname{Nat}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Fin}{\mathbf{Fin}_{+}}
\newcommand{\cU}{\mathcal U}
\newcommand{\cX}{\mathcal X}

\newcommand{\cD}{\mathcal D}
\newcommand{\ev}{\operatorname{ev}}

\newcommand{\byline}{Written by ChatGPT (OpenAI) in collaboration with Jian-Tong Hou}
\newcommand{\paperhead}[2]{%
\pagestyle{fancy}\fancyhf{}\fancyhead[L]{\small\color{ink}#1}
\fancyhead[R]{\small\color{ink}Tensor geometry}\fancyfoot[C]{\thepage}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}#2\par}
\medskip
{\normalsize\byline\par}
\smallskip{\small Research preprint\quad$\cdot$\quad 4 January 2027\par}
\end{center}}
\hypersetup{pdftitle={A categorical approach to Euclidean tensor geometry: configurations and exact restriction}}

\newcommand{\Set}{\mathbf{Set}}
\newcommand{\PP}{\mathcal P}

\newcommand{\cO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\begin{document}
\paperhead{Configurations and exact restriction}{A categorical approach to Euclidean tensor geometry:\\[3pt] Configurations and exact restriction}
\begin{abstract}
A finite configuration of points assigns a cost to each tensor placed on it. Which part of tensor restriction can be recovered by varying the configuration and the target of the cost function? We describe scaled real characters as a presheaf on finite labels and then allow ordered semiring targets. We prove that the functor of subadditive multiplicative points, tested on finite ordered semirings with least nonzero unit and their ultraproducts, determines the exact ordered tensor semiring and all placement maps. The proof uses naturality with respect to every target morphism. A pair of comparison maps singles out the original elements inside an ultraproduct. Direct sum is recovered by an order maximum among the additively indecomposable observations and zero.
\end{abstract}
\noindent\textbf{Research and writing.} Jian-Tong Hou proposed the research direction and questioned the arguments. ChatGPT (OpenAI) developed mathematical arguments in dialogue with Hou and wrote the English text, including the proofs. Hou is the human contributor. No formal verification or institutional endorsement is claimed.

\section{Two ways to vary a measurement}

In the Euclidean construction of OpenAI \cite[Theorem 1.1]{E}, the cost of sharing a bit between two positions is their distance. For a finite set of positions the corresponding diagonal cost is the normalized mean width of their convex hull. Consider an equilateral triangle of side $L$. One bit shared by all three vertices costs $3L/2$. Three independent bits, one along each side, cost $3L$. Geometry records which indices are shared.

We consider two different changes to this experiment. One can move, duplicate or forget the labels of a configuration. This gives a presheaf of real measurements. One can also keep the labels and change the ordered semiring where a measurement takes values. The second variable allows a reconstruction of exact, single-copy restriction. The two changes are linked by a small defect of additivity: inserting an unused site can introduce an extra branch index in a direct sum.

In all, a tensor is,
categorically, determined by how it responds to all admissible probes, and classes of tensors themselves can be recovered from the naturality of these responses.
As stack beyond scheme, the natural transformation could encode information beyond the pure tensor mention by OpenAI in \cite{E}

\subsection{Notation and the main result}

Fix a field $k$. For a finite nonempty set $I$, a tensor has one finite-dimensional vector space at each $i\in I$. Write $T\leq U$ if local linear maps take $U$ to $T$. Let $A_I$ be the set of mutual-restriction classes. Its direct sum $\oplus$ uses the two diagonal blocks of the local direct sums. Multiplication regroups a tensor product by site. These operations make $A_I$ an ordered commutative semiring \cite{S}. Write $\one$ for the class of a nonzero pure tensor. For one site the semiring is Boolean. We retain neither bases nor the individual maps witnessing a restriction.

All ordered semirings below are commutative and nontrivial, with least element zero and monotone operations. Morphisms preserve $0,1$, both operations and the order. Write $V$ for the underlying-set functor. For a positive integer $m$ set
\[
 \cX_m(I,R)=\left\{\phi:A_I\to R\
 \left|\ \begin{array}{l}
 \phi\text{ preserves }0,1,\text{ multiplication and order},\\
 \phi(T\oplus U)\leq m\big(\phi(T)+\phi(U)\big)
 \end{array}\right.\right\}.
\]
Here $m$ denotes repeated addition. In particular the maps in $\cX_1$ are subadditive. They need not be morphisms of ordered semirings. In the target variable we always use strict morphisms.

Fix an infinite cardinal $\kappa\geq |k|$. Let $\cU$ be the full category, up to isomorphism, of finite ordered semirings in which $1$ is the least nonzero element and ultraproducts of these semirings over sets of size at most $\kappa$. Choose representatives in a sufficiently large universe. In particular the arrows include homomorphisms that have no coordinatewise description in a chosen presentation.

\begin{theorem}\label{main}
The functor $\cX_1:\Fin^{\mathrm{op}}\times\cU\to\Set$ determines each ordered semiring $A_I$ and the maps induced by every function of labels. More precisely let
\[
 \cO(I)=\Nat_{\cU}(\cX_1(I,-),V),\qquad
 S(I)=\{0\}\cup\{\text{nonzero additive indecomposables in }\cO(I)\}.
\]
Use the pointwise order and operations on $\cO(I)$. Then $T\mapsto\ev_T$, with $\ev_T(\phi)=\phi(T)$, identifies $A_I$ with $S(I)$, preserving multiplication and order. Its direct sum is recovered by
\begin{equation}\label{max}
 \alpha\boxplus\beta=
 \max\{\gamma\in S(I):\gamma\leq\alpha+\beta\}.
\end{equation}
Here $\Fin$ denotes finite nonempty sets and all functions.
\end{theorem}

The proof proceeds by representing subadditivity on a semiring of formal sums, then proving an evaluation theorem for the restricted test category. The latter is the substantive issue. Yoneda would give evaluation immediately if the representing object were itself an allowed target. With restricted targets such a conclusion can fail, as the classical codensity examples in \cite{L} illustrate.

\section{Label maps and real configurations}

\subsection{Placement}

Given $x:I\to J$, write $G_xT$ for the tensor formed by grouping all factors in each fibre of $x$, with the empty product equal to $k$. This operation preserves multiplication, the order, zero and the unit. It is functorial on classes and satisfies
\begin{equation}\label{lax}
 G_x(T\oplus U)\leq G_xT\oplus G_xU .
\end{equation}
In a nonempty fibre, include each of the two grouped blocks on the right in its corresponding pure block in the product of sums on the left. In an empty fibre fold the two scalar directions onto one. This realizes the restriction. When $x$ is surjective the projections back onto the two pure blocks give equality. For the inclusion of two sites into three, $G_x(\one\oplus\one)$ has third flattening rank one, whereas $G_x\one\oplus G_x\one$ has rank two.

It follows that $\phi\mapsto\phi G_x$ acts contravariantly on every $\cX_m$. Postcomposition by target morphisms commutes with this action. An insistence on strictly additive points in the label variable would lose this construction.

\subsection{The real locus}

Let $K_I=\Hom_{\ord}(A_I,\R_{\geq0})$ for $|I|\geq2$. We use the usual operations and order on the nonnegative reals. This target is being considered separately from $\cU$. Let $\eps$ take value one on every nonzero tensor and zero at zero. The calculation below expands the diagonal normalization and binomial argument in \cite[\S2.2]{E} to keep track of the constant $m$.

\begin{proposition}\label{scale}
For $|I|\geq2$ one has
\[
 \cX_m(I,\R_{\geq0})=
 \{\eps\}\ \sqcup\
 \{\chi^c:\chi\in K_I,\ 0<c\leq1+\log_2 m\}.
\]
The positive scale and character are unique. For one site only $\eps$ occurs.
\end{proposition}
\begin{proof}
Set $\Delta(q)=q\cdot\one$ and $c=\log_2\phi(\Delta(2))\geq0$. The diagonals multiply their dimensions. Comparing $q^n$ with the two powers of two surrounding it and taking $n$th roots gives $\phi(\Delta(q))=q^c$ for every positive integer $q$. Since $\one\leq T\leq\Delta(R(T))$ for nonzero $T$ of tensor rank $R(T)$, scale zero gives $\eps$.

For $c>0$ take nonzero $T,U$ and put $a=\phi(T)^{1/c}$ and $b=\phi(U)^{1/c}$. Group the expansion of $(T\oplus U)^n$ by the number $j$ of occurrences of $T$. The blocks are $\Delta(\binom nj)T^jU^{n-j}$. With $M_n=\max_j\binom nj a^jb^{n-j}$, projection onto a largest block and a balanced binary summation of all blocks give
\[
 M_n^c\leq\phi(T\oplus U)^n
 \leq m^{\lceil\log_2(n+1)\rceil}(n+1)M_n^c .
\]
Indeed one can pad the tree by zeros to a power of two. Each level contributes at most a factor $m$. Since $M_n\leq(a+b)^n\leq(n+1)M_n$, taking roots gives additivity of $\chi=\phi^{1/c}$. A zero input is immediate. Taking $T=U=\one$ gives $2^c\leq2m$. Conversely $(u+v)^c\leq\max(1,2^{c-1})(u^c+v^c)$ proves sufficiency. The diagonal of size two determines $c$. The one-site assertion follows from the two-element domain.
\end{proof}

\subsection{The category of configurations}

Write $\PP(I)$ for the logarithms on nonzero tensors of the union of the real loci over $m$. It is a presheaf by \eqref{lax}. The zero price is the fully coincident type. The value of a binary wire $E_{ij}(2)$, the binary diagonal padded outside $\{i,j\}$, gives the distance between labels $i$ and $j$. It is nonnegative and symmetric. A shared index from $i$ to $j$ and another from $j$ to $\ell$ can be contracted at $j$ by the equality functional to give the wire from $i$ to $\ell$. This proves the triangle inequality. Binary wire prices determine the prices of $q$-ary wires by the same power comparison as above.

Here is a categorical formulation that does not require fixing one ambient Euclidean space. A spectral space consists of a nonempty set $A$ with a type in $\PP(S)$ on every finite nonempty subset $S\subseteq A$, compatible under inclusions and with positive distances on distinct points. Price-preserving maps are the arrows. For $N_A(I)=A^I$, call $\tau:N_A\to\PP$ separated when the preimage of the zero two-point type is exactly the diagonal.
\begin{proposition}
The category of spectral spaces is equivalent to the full subcategory of the presheaf slice over $\PP$ on the separated objects $N_A\to\PP$, for $A$ nonempty.
\end{proposition}
\begin{proof}
Given a space, evaluate a tuple by pulling the type of its image back along the surjection onto that image. Compatibility under inclusion gives naturality for arbitrary functions. Conversely evaluate $\tau$ on each inclusion $S\hookrightarrow A$. Naturality gives compatible types and separation gives the metric condition. Factoring every tuple through its image shows the two constructions are inverse. Finally a map $N_A\to N_B$ is induced by its singleton component, by naturality at each coordinate. Commuting over $\PP$ says exactly that the corresponding set map preserves prices.
\end{proof}

This description reconstructs spaces of configurations. The next question concerns the exact tensor classes being measured. It uses the additional target variable.

\section{Two evaluation results for restricted targets}

We first formulate a criterion independent of tensors. Let $B$ be an ordered semiring of cardinality at most $\kappa$, with $1$ least among nonzero elements. Suppose it admits finitely many morphisms $s_i:B\to\N$, $1\leq i\leq r$, $r\geq1$, such that, writing $h=\max_i s_i$ and $w=\sum_i s_i$,
\begin{enumerate}
\item $h(b)=1$ exactly for $b=1$,
\item $b<b'$ implies $w(b)<w(b')$.
\end{enumerate}
Each $s_i$ is positive on nonzero elements by monotonicity. Put $X_B(R)=\Hom_{\ord}(B,R)$. For any full test category $\mathcal C$ we have evaluation
\begin{equation}\label{evaluation}
 B\longrightarrow\Nat_{\mathcal C}(X_B|_{\mathcal C},V|_{\mathcal C}),
 \qquad b\longmapsto(\phi\mapsto\phi(b)).
\end{equation}
The pointwise operations on the right are natural because target arrows are strict. Use an ambient universe allowing the indicated functor categories.

\subsection{Truncation and finite height}

For $n\geq1$ keep every element of height $h\leq n$ individually and identify the rest with a top $\infty$. Denote the quotient by $q_n:B\to Q_n$. Indeed $h(x+y)\geq h(x)$ and $h(xy)\geq h(x)$ for $y\ne0$, so overflow is absorbing except for multiplication by zero. Keep the induced order among old elements. Monotonicity of $h$ and absorption show that this is an ordered semiring quotient. As $w\leq rn$ before overflow, every chain in $Q_n$ has at most $rn+2$ elements. The same construction on $\N$ gives $\pi_n:\N\to C_n$.

\begin{theorem}\label{height}
Evaluation \eqref{evaluation} is an isomorphism of ordered semirings on the full test category of finite-height ordered semirings and $\N$. If each $Q_n$ is finite, finite ordered semirings and $\N$ suffice.
\end{theorem}
\begin{proof}
Let $\alpha$ be natural. For a finite nonempty family of points with finite-height targets, form the image of their joint map with the induced order. It has finite height since the product does. Applying naturality to the projections shows that one $b\in B$ realizes all the prescribed values of $\alpha$ on that family. The image is finite when the targets are finite.

Choose $n>\max_i\alpha_{\N}(s_i)$ and apply this observation to $q_n$ and all $\pi_n s_i$. By naturality the latter values have not overflowed. Thus the common $b$ has $h(b)<n$, and its fibre under $q_n$ is a singleton. Pairing $q_n$ with any further finite-height point forces the same $b$. Truncating any $\N$-valued point at every cutoff proves agreement there too. Finally the $q_n$ jointly reflect order since a sufficiently large cutoff retains any given pair with its original order. The proof for finite targets is identical when all $Q_n$ are finite.
\end{proof}

\subsection{Ultraproducts of finite targets}

\begin{theorem}\label{ultra}
Evaluation \eqref{evaluation} is an isomorphism of ordered semirings for $\mathcal C=\cU$.
\end{theorem}

\begin{proof}
\emph{Finite local tables.}
For finite $F\subseteq B$ let $Q(F,n)=q_n(\langle F\rangle)$, where the brackets denote the generated subsemiring. This is finite even if $Q_n$ is infinite. Expand a polynomial expression without overflow as a sum of nonzero monomials. There are at most $n$ summands by applying $s_1$. After deleting factors equal to one, every factor contributes at least two to the product of its $r$ weights. For a monomial $t$ of length $l$ this gives $2^l\leq\prod_i s_i(t)\leq n^r$. There are only finitely many such words on $F$. The extra overflow value creates at most one more element. The inherited order makes the unit the least nonzero element.

\emph{A single test containing $B$.}
Index by pairs $j=(F_j,n_j)$ ordered by inclusion and increasing cutoff. Choose an ultrafilter $\cD$ containing the tails of this directed set, whose cardinality is at most $\kappa$. Put
\[
 U=\prod_{\cD} Q(F_j,n_j),\qquad
 e(b)=[\,q_{n_j}(b)\ \text{if }b\in F_j,\quad 0\ \text{otherwise}\,]_{\cD}.
\]
Every fixed finite calculation and comparison is faithfully represented on a tail. Hence $e$ is a morphism reflecting order. In particular $U$ belongs to the test category while $B$ itself need not do so.

\emph{Comparison maps.}
Call $u=[u_j]$ bounded if, on a $\cD$-large set, its entries have not overflowed and their unique lifts $t_j\in B$ have $h(t_j)$ bounded by a single ordinary integer. Extend such lifts arbitrarily elsewhere. This definition is independent of the representatives. Since
\[
 h(a+b)\leq h(a)+h(b),\qquad h(ab)\leq h(a)h(b)
\]
and $n_j$ eventually exceeds every fixed integer, the bounded elements form a downward closed subsemiring. Adding any element to an unbounded one or multiplying it by a nonzero element leaves it unbounded, by the least-element assumptions.

For $R\in\cU$ let $L(R)=(R^{\cD})^+$ be its ultrapower with a fresh greatest element $\Omega$ adjoined. It absorbs addition and multiplication by nonzero elements, with $0\Omega=0$. These rules work because sums of nonzero elements and products of nonzero elements cannot vanish. To see that $L(R)$ is an allowed test, present $R$ as an ultraproduct of finite factors, including a one-factor presentation if necessary. Add a new top to each finite factor. In any ultraproduct an element is either the new top almost everywhere or an old element almost everywhere. Flatten the iterated ultraproduct using the product ultrafilter, whose index set still has size at most $\kappa$. Explicitly a set of pairs is large when its inner sections are large for a $\cD$-large set of outer indices.

For $\phi:B\to R$ there are two target morphisms
\[
 \delta_R:R\to L(R),\quad a\mapsto [a]_{\rm const},
 \qquad
 b_\phi:U\to L(R),\quad
 u\mapsto
 \begin{cases}
 [\phi(t_j)]_{\cD}&u\text{ bounded},\\
 \Omega&u\text{ unbounded}.
 \end{cases}
\]
For bounded inputs the lifts preserve each fixed calculation on a large set, and their order is the original order. Downward closure deals with mixed comparisons. Since $\phi$ sends every nonzero element above or equal to one, a bounded nonzero input has nonzero image. This proves compatibility with mixed products as well. By construction $b_\phi e=\delta_R\phi$.

\emph{An equalizer.}
For $\alpha$ on the right of \eqref{evaluation} put $u=\alpha_U(e)$. With $\phi=e$, naturality gives
\[
 b_e(u)=\alpha_{L(U)}(b_e e)
       =\alpha_{L(U)}(\delta_U e)=\delta_U(u).
\]
The right side is old, so $u$ is bounded. Equality in the outer ultrapower then says
\[
 \{j:e(t_j)=u\text{ as elements of }U\}\in\cD .
\]
For one such index with a valid lift set $b=t_j$. We have $u=e(b)$. This step requires equality in the whole inner ultraproduct, not just equality at a single matching coordinate. For arbitrary $\phi$ we now get
\[
 \delta_R(\alpha_R(\phi))=b_\phi(e(b))=\delta_R(\phi(b)).
\]
The diagonal map is injective. Thus $\alpha$ is evaluation at $b$, and $e$ reflects order, proving the assertion.
\end{proof}

\subsection{Strict tensor points}

For $|I|\geq2$ take $B=A_I$ and $s_i=r_i$, the single-site flattening ranks. Flattening a direct sum gives a block matrix after zero rows and columns are discarded, and flattening a product gives a Kronecker product up to permutations. Thus the $r_i$ are morphisms. A restriction preserving all local ranks is invertible on the minimal local supports, since each local map must surject between spaces of equal dimension. Hence every strict inequality increases the sum of the ranks. If all local ranks equal one the class is the unit. Both theorems apply, and over a finite field each $Q_n$ is finite because the retained classes have representatives of local dimensions at most $n$. For one site $A_I$ is itself an allowed finite target and ordinary Yoneda suffices.

\section{From natural observations to single tensors}

\subsection{A formal sum for every observation}

Let $M_I=A_I\setminus\{0\}$ under multiplication. Define $B_{I,m}$ using the monoid semiring $\N[M_I]$ with symbols $[T]$, setting $[0]=0$ and $[T][U]=[TU]$. Use the least compatible preorder generated by
\begin{equation}\label{gen}
 0\leq[T],\qquad [T]\leq[U]\quad(T\leq U),\qquad
 [T\oplus U]\leq m([T]+[U]).
\end{equation}
For $m=1$ this presentation expresses multiplicative, subadditive maps in the sense of halos \cite[Definition 2]{Pau}. It is related to the monomial ordered blueprint construction \cite[Remark 2.7]{Lor}. We give the ordered-semiring argument explicitly.

Let $\ell$ count terms with multiplicity. None of the elementary comparisons decreases length. Every nontrivial use of the last relation increases length, except that a zero multiplier gives equality. Thus comparisons of equal length reduce to matching terms bijectively along tensor inequalities. Mutual comparisons give a permutation by composing the matchings. Around each cycle all terms must agree by antisymmetry in $A_I$. This proves antisymmetry on the formal sums. Also $[1]$ is least among nonzero elements, since it lies below every nonzero term and all other terms are nonnegative.

Extending a map on the symbols by addition gives a natural bijection
\[
 \cX_m(I,R)\cong\Hom_{\ord}(B_{I,m},R).
\]
Indeed order preservation is equivalent to the three families of inequalities in \eqref{gen}. To apply Theorem~\ref{ultra} use the weights
\[
 s_0(w)=\ell(w),\qquad s_i(w)=\sum_\nu r_i(T_\nu),
 \qquad w=\sum_\nu[T_\nu].
\]
Here terms are nonzero. For a singleton label set use $\ell$ alone. The weights preserve both operations and the generating comparisons. In particular the local ranks are additive on actual direct sums for at least two sites. The length detects a genuine splitting even when every other weight is unchanged. At equal length a strict comparison strictly increases some local rank by the matching description. Maximum weight one forces just the unit term. Consequently
\begin{equation}\label{repr}
 \Nat_{\cU}(\cX_m(I,-),V)\cong B_{I,m}
\end{equation}
as ordered semirings. This is an evaluation result on the restricted targets, beyond the formal presentation.

\subsection{Why the first layer is enough}

\begin{proof}[Proof of Theorem~\ref{main}]
The nonzero indecomposables for formal addition are exactly the singleton terms. By \eqref{repr} these are the $\ev_T$ with $T\ne0$. Their order agrees with the tensor order, and products are singleton terms. In the first layer there is a further equivalence
\[
 [Z]\leq [T_1]+\cdots+[T_s]
 \quad\Longleftrightarrow\quad
 Z\leq T_1\oplus\cdots\oplus T_s .
\]
For the forward implication send each formal sum to its actual direct sum. This is an order-preserving semiring morphism by \eqref{gen}, whether or not $A_I$ belongs to $\cU$. For the reverse implication compare singletons first and then split repeatedly. With $s=2$ the greatest eligible singleton or zero is exactly $[T_1\oplus T_2]$. This proves \eqref{max}, including zero inputs.

For $x:I\to J$, precompose an observation with the pullback $\cX_1(J,-)\to\cX_1(I,-)$. It sends $\ev_T$ to $\ev_{G_xT}$, hence restricts to the desired placement on the identified copies. Functoriality follows from the original pullbacks.
\end{proof}

For instance $\ev_{\one}+\ev_{\one}$ is a formal sum of two units whereas $\ev_{\one\oplus\one}$ consists of one symbol. Their lengths are different even when a strict numerical character gives them the same value. Formula~\eqref{max} identifies the second observation by its position below the first.

\subsection{What is lost when the layers are forgotten}

Put $\cX=\bigcup_{m\geq1}\cX_m$. An observation on the union is a compatible sequence of observations on the layers. The restriction maps in \eqref{repr} are the identity on formal sums. Thus the resulting order is the intersection of the layer orders. It is precisely the order given by injecting the terms on the left into those on the right along tensor inequalities. Indeed choose $m>\ell(w')+1$ in a comparison $w\leq w'$. Any nontrivial splitting would produce at least $m$ terms, which could never disappear. The remaining relations permit matching and adjoining extra terms. Conversely such a matching works in every layer.

For two or more sites, $[\one\oplus\one]$ therefore fails to lie below $[\one]+[\one]$ in this intersection order. The proof of the maximum formula uses the first layer specifically. We leave open whether that layer can be recognized intrinsically from the unmarked union. Our reconstruction also does not assert that real characters alone suffice, or that the comparison witnesses can be reconstructed from their existence.

\end{document}